\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multicol,graphicx}
\usepackage{longtable}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[colorlinks=true,linkcolor=linkred,citecolor=citeblue,urlcolor=urlgreen,pdfusetitle,bookmarksnumbered=true,pdflang={en}]{hyperref}

\makeatletter
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}%
  {1.5ex plus .3ex}{.6ex}{\normalfont\bfseries}}
\makeatother
\setlist[enumerate]{itemsep=2pt, topsep=3pt}
\setlist[itemize]{itemsep=2pt, topsep=3pt}
\allowdisplaybreaks[1]
\newtheorem{introtheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\F}{\mathbb F}

\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\date{30 December 2026}
\newcommand{\reviewtitle}{\maketitle\tableofcontents}
\tikzset{mid/.style={draw,rounded corners=1pt,align=center,font=\small,inner sep=5pt},
main/.style={mid,thick,fill=black!5},ext/.style={mid,dashed,draw=citeblue},
arr/.style={-{Stealth[length=2mm]}}}
\title[Relations at weight eight and high odd weights]{Relations at weight eight, shuffle coordinates\\ and products at high odd weights}
\subjclass[2020]{11M32, 11S40, 11Y16}
\keywords{Multiple harmonic sums, $p$-adic periods, simultaneous congruences, shuffle algebra}
\begin{document}
\begin{abstract}
For $41\,533$ primes we compute an ordered double harmonic residue and
a product of single residues. The exact minimum supremum norm of the
linear congruence lattice has $108\,424$ decimal digits. We certify
bounds through homogeneous degree five and general degree three.
A finite Jacobian test decides algebraic independence of shuffle
expressions of arbitrary word length. Injectivity of the numerical
period map remains open. Using Luo's restriction estimate we
obtain independent products of bounded degrees in mixtures of
high odd weights. In one interval up to $J$ we select
$\gg(J^2/\log J)^{1/3}$ disjoint mixtures of at most three terms
each. For a subfamily of size $\gg(J/\log J)^{1/2}$, multiplying
the list consisting of one and the selected mixtures by each
of $1,z_3^*,z_5^*$ gives a rationally independent family of
finite zeta expressions. Allowing overlap, we obtain all mixed monomials of any fixed total degree or less on a growing family from one interval. In each rational pencil of the three low coordinates at most one projective quadratic has support of upper relative density below $0.01405707$. In positive degrees up to $d\ge2$ all forms with upper relative support density below $0.02811414/d$ share a squarefree factor of degree at least two if such forms exist. We test the specified product through one million.
\end{abstract}
\reviewtitle
\par\medskip\begingroup\small\noindent\textbf{Main results.} \hyperref[w:height]{\ref*{w:height}~finite bound}
$\cdot$ \hyperref[w:jac]{\ref*{w:jac}~all lengths}
$\cdot$ \hyperref[w:quant15]{\ref*{w:quant15}~disjoint mixtures}
$\cdot$ \hyperref[w:mixed16]{\ref*{w:mixed16}~mixed products}
$\cdot$ \hyperref[w:pencil17]{\ref*{w:pencil17}~a quadratic exception}.\par\endgroup\medskip

\section{Introduction and main results}
Let $p$ range over primes $13\le p\le500000$. Write
\[
 h_b=\sum_{i=1}^{p-1}i^{-b},\qquad
 T=\sum_{a=1}^5(6-a)\sum_{1\le i<j<p}i^{-a}j^{a-7},
 \quad l_b=\frac{h_{b-1}}{(b-1)p}\pmod p\quad(b=3,5,7,9).
\]
Our data are
\[
 z_p=-\frac{pT-7h_6/6-7h_2h_4/4}{5p^2}\pmod p,\qquad
 u_p=l_3 l_5.
\]
The numerator is divisible by $p^2$ for every $p\ge13$.
Indeed the power-sum computation in Section~\ref{s:single18}
gives $h_6/(6p)\equiv B_{p-7}/7$. Replacing both inverse powers
in the double sum by the exponents $p-1-a,p-8+a$ and summing
the first variable by Faulhaber's formula leaves only the term
with Bernoulli index $p-7$. The outer exponent $2p-8-k$ is a
multiple of $p-1$ only at $k=p-7$ in $0\le k\le p-1-a$.
Hence
\[
 T\equiv B_{p-7}\sum_{a=1}^5(6-a)(-1)^{7-a}\binom7a/7
   =B_{p-7}\pmod p .
\]
Both $h_2,h_4$ vanish modulo $p$ by summation in the unit group.
This proves divisibility. In the normalization of the companion
article \cite[Theorem 6.2 and equation (30)]{III} these are
the first digits of $Z_p=\zeta_p^{\rm De}(2,6)$ and
$U_p=L_p(3,\omega^{-2})L_p(5,\omega^{-4})$, with $\omega$ the
Teichm\"uller character. We state the result for any lifts of the digits.
Write $H(P)$ for the maximum absolute coefficient after clearing
denominators and dividing by the common content.

\begin{introtheorem}[Finite certificate]\label{w:height}
Choose any $Z_p,U_p\in\Z_p$ with the displayed reductions. For a
nonzero $P\in\Q[T_0,Y,W]$ satisfying $P(p,Z_p,U_p)=0$ at every
prime of the interval, $H(P)$ has at least the following number of
decimal digits. Degrees refer to $Y,W$ only.
\[
\begin{array}{l|rrrrr}
 d&1&2&3&4&5\\\hline
 \text{homogeneous of degree }d&108424&72283&54212&43370&36141\\
 \text{total degree at most }d&72283&36141&21685&\text{--}&\text{--}
\end{array}
\]
The exact minimum for nonzero integer pairs $(a,b)$ satisfying
$a u_p+b z_p\equiv0\bmod p$ at all these primes lies in
\[
 [4.53870605422364,\,4.53870605422365)\cdot10^{108423}.
\]
\end{introtheorem}
Section~\ref{w:cert} proves the statement by finite integer arithmetic.
The exact integer is in \texttt{minimum.txt}. The minimization is over
residue constraints and does not produce a rational equality of periods.

Let $\mathcal S$ be the shuffle algebra over a characteristic zero field
$K$ on a finite alphabet. Pair words with series in noncommuting dual
letters by coefficient extraction. Give the dual letters coproduct
$\Delta x=x\otimes1+1\otimes x$ extended multiplicatively for
concatenation. A polynomial $L$ is primitive if
$\Delta L=L\otimes1+1\otimes L$. Choose a homogeneous basis
$L_1,\ldots,L_m$ of primitives of lengths $1$ through $n$ by
solving these linear equations at each length, starting with the
letters themselves. For shuffle expressions $D_i$ supported in
lengths at most $n$ put
\[
          F_i(t)=\left\langle D_i,\exp\left(\sum_{j=1}^m t_jL_j\right)\right\rangle .
\]
\begin{introtheorem}[All word lengths]\label{w:jac}
For $D_1,\ldots,D_r$ as above,
\[
 \operatorname{trdeg}_K K(D_1,\ldots,D_r)
    =\operatorname{rank}_{K(t)}\left(\frac{\partial F_i}{\partial t_j}\right).
\]
Over the field generated by all letters the additional transcendence
degree is the rank with length-one columns deleted. The exponential
can be truncated after the $n$th term.
\end{introtheorem}
See Section~\ref{w:shuffle}. Brown's word coordinates
\cite[\S6.1]{Brown} motivate the second test.

\subsection{Products with high odd weights}
The next result is independent of the two tests above.
Put $\mathcal A=(\prod_p\F_p)/(\bigoplus_p\F_p)$ and write
$D$ for the further quotient in which support of upper relative
prime density zero is ignored, as in Section~\ref{s:boxes}.
For odd $j\ge3$ put $z_j^*=(B_{p-j}/j)_p$, with zero at
$p\le j+1$. Let $c_*$ be as in Luo \cite[Theorem~5.1]{Luo}.
For large integers $J$ put
\[
 R_J=\left(\frac J{\log(2J)}\right)^{1/2},\qquad
 T_J=\left(\frac {J^2}{\log(2J)}\right)^{1/3},\qquad
 L_J=R_J^2/T_J .
\]
\begin{introtheorem}[Disjoint mixtures in one interval]\label{w:quant15}
There is an absolute $c>0$ such that for all sufficiently
large $J$ the following holds. Among the odd weights
$c_*J<j\le J$ forbid any set of at most $cT_J$ weights.
One can choose $\lfloor cT_J\rfloor$ sums
$w=\sum_j a_j z_j^*$ on pairwise disjoint sets of at most
three remaining weights each, with nonzero coefficients
in $\{1,2,3\}$. These sums can be arranged in groups of
$\lfloor cL_J\rfloor$ sums, except possibly a shorter last
group. If there are no forbidden weights, the first group
can instead have $\lfloor cR_J\rfloor$ sums.
For each group $\mathcal G$ the list
\[
  1,\ z_3^*,\ z_5^*,\qquad
  w,\ z_3^*w,\ z_5^*w\quad(w\in\mathcal G)
\]
is rationally independent in $D$ and in $\mathcal A$.
Every rational combination with coefficients not all zero
in this list has support of upper relative prime density
greater than $1/(500J)$.
\end{introtheorem}
Section~\ref{s:boxes} proves this using Luo's uniform estimate
for rational affine spaces \cite[Theorem~5.1 and Proposition~6.1]{Luo}.
Theorem~\ref{t:groups15} treats arbitrary fixed coefficient
spaces and all powers up to a prescribed degree. The joint
independence is within each group. No assertion is made about
the product of the two fixed low weights.

\begin{introtheorem}[Mixed products]\label{w:mixed16}
For each fixed $h\ge1$ and all sufficiently large $J$ one can
choose integral mixtures $w_i$ of odd weights $c_*J<j\le J$,
allowing overlap, with
\[
 m=\lfloor c_h(J/\log(2J))^{1/(2h)}\rfloor,\qquad c_h>0,
\]
such that the following family is rationally independent in
$D$ and $\mathcal A$:
\[
 \left(e\prod_{i=1}^m w_i^{\alpha_i}\right)_{
 e\in\{1,z_3^*,z_5^*\},\ \alpha\in\Z_{\ge0}^m,\ |\alpha|\le h}.
\]
\end{introtheorem}
See Section~\ref{s:mixed16} for the proof from
Theorem~\ref{t:mixed16} and Luo's restriction estimate.

\subsection{How many low-weight products can vanish?}
Write $V=\langle 1,z_3^*,z_5^*\rangle_{\Q}$. This next statement
uses ordinary homogeneous degree in two chosen coordinates,
independent of the arithmetic weights. The density is relative
to primes as in Section~\ref{s:boxes}.

\begin{introtheorem}[At most one exceptional quadratic]\label{w:pencil17}
Use the estimate of Luo \cite[Theorem 1.1]{Luo}. For independent
$U,V_0$ in $V$, the ordinary homogeneous kernel of evaluation at
$(U,V_0)$ in either $D$ or $\mathcal A$ is zero or is generated
by one squarefree homogeneous polynomial of degree at least two.
Among all nonzero rational binary quadratics up to scalar, at
most one has evaluated support of upper relative density less than
\[
                         0.01405707 .
\]
For $U=z_3^*$ and $V_0=z_5^*$, the product $UV_0$ is nonzero
at exactly $78\,491$ primes $13\le p\le10^6$. The only missing
primes in this interval are $37$ and $16843$.
\end{introtheorem}
Section~\ref{s:pencil17} proves the separation bound and the finite
claim independently. The bound does not identify the exceptional
quadratic, if one exists.

\section{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}[node distance=6mm]
\node[mid,text width=55mm] (a) {Ordered intervals and\\descending summation};
\node[mid,below=of a,text width=55mm] (b) {Congruence lattice\\Lemma \ref{w:bound}};
\node[main,below=of b,text width=55mm] (c) {Theorem \ref{w:height}\\height and exact minimum};
\node[ext,below=of c,text width=55mm] (d) {Period application requires\\the digit identification \cite{III}};
\node[mid,right=10mm of a,text width=55mm] (e) {Primitive logarithm\\and word separation};
\node[mid,below=of e,text width=55mm] (f) {Polynomial relations\\and differentials};
\node[main,below=of f,text width=55mm] (g) {Theorem \ref{w:jac}\\shuffle rank};
\node[ext,below=of g,text width=55mm] (i) {Example in Brown's\\coordinates \cite{Brown}};
\foreach \x/\y in {a/b,b/c,c/d,e/f,f/g,g/i}\draw[arr] (\x)--(\y);
\end{tikzpicture}
\end{center}
Dashed boxes are applications with additional identifications.
There is no implication between the columns.
\begin{center}
\begin{tikzpicture}[node distance=5mm]
\node[ext,text width=52mm] (a) {Luo \cite[Theorem~5.1]{Luo}\\restriction after deletions};
\node[mid,right=9mm of a,text width=52mm] (b) {Lemma~\ref{l:select15}\\formal differentiation};
\node[main,below=of b,text width=52mm] (c) {Theorem~\ref{t:groups15}\\powers in disjoint groups};
\node[main,below=of a,text width=52mm] (d) {Theorem~\ref{w:quant15}\\three low coefficients};
\draw[arr] (a)--(b);\draw[arr] (b)--(c);\draw[arr] (c)--(d);
\node[mid,below=of c,text width=52mm] (e) {Directional derivatives\\Theorem~\ref{t:mixed16}};
\node[main,below=of d,text width=52mm] (f) {All mixed products\\Theorem~\ref{w:mixed16}};
\draw[arr] (a.west)--++(-4mm,0)|-([yshift=-2.5mm]d.south)-|(e.north);
\draw[arr] (e)--(f);
\end{tikzpicture}
\end{center}
The dashed input here is external. Luo's Theorem~1.1 also
supplies the density for the three-dimensional specialization
and the separation in Theorem~\ref{w:pencil17}. The finite part
of that theorem uses a separate interval sum.

\section{The integer certificate}\label{w:cert}
\begin{lemma}\label{w:bound}
Let $D$ be the product of the primes and choose a column
$r\in\Z^n$ nonzero modulo each prime. If each row of an integral
square matrix $B$ is orthogonal to $r$ modulo $D$ and
$|\det B|=D$, then its rows span the congruence lattice.
For $C=DB^{-1}$ every nonzero lattice vector $v$ satisfies
\[
       \|v\|_\infty\ \ge\
       \left\lceil\frac D{\max_j\sum_i|C_{ij}|}\right\rceil.
\]
\end{lemma}
\begin{proof}
The map $v\mapsto vr$ onto $\Z/D\Z$ is surjective by solving in a
nonzero coordinate separately modulo each prime and using the Chinese
remainder theorem. Equality of indices proves the basis assertion.
The adjugate formula gives integral $C$. The row $vC/D$ is nonzero
and integral. Bound its largest absolute coordinate below by one
and above by the column sum times $\|v\|_\infty/D$.
\end{proof}
\begin{proof}[Proof of Theorem \ref{w:height}]
Write the primitive polynomial as $T_0^j(P_0(Y,W)+T_0P_1)$ with
$P_0\ne0$. Divide the equality by $p^j$ in $\Q_p$ and then reduce.
Thus $P_0(z_p,u_p)=0$ modulo $p$ at every prime. We retain any
common factor of the coefficients of $P_0$. Its norm is bounded by
the height of the entire polynomial.

For the homogeneous test take the Chinese remainders of
$(z_p^i u_p^{d-i})_{i=0}^d$ as coordinates of $r$. For the second
test concatenate these lists in increasing degree starting with zero.
The data give $z_p=0$ only at $91367$, and $u_p=0$ only at $37,16843$,
so both vectors meet the lemma's hypotheses. The verifier constructs
$D,r$ by dividing the interval into halves. For residues $a,b$ modulo
coprime $m,n$ the combination is $a+m((b-a)m^{-1}\bmod n)$.
Each basis is checked by multiplying by $r$, taking the absolute
determinant and verifying $CB=DI_n$ with integral entries. Here are
the first six significant digits from Lemma~\ref{w:bound} before
optimizing the first entry.
\[
\begin{array}{c|rrrrr}
d&1&2&3&4&5\\\hline
\text{homogeneous}&396129&202347&362113&128792&619097\\
\text{general}&168439&609365&115507&\text{--}&\text{--}
\end{array}
\]
For $n=2$ take $H$ equal to the smaller row norm. If
$\|v\|_\infty\le H$, the absolute coefficients of $v$ in the basis
are bounded by $\lfloor H\sum_i|C_{ij}|/D\rfloor$.
The two bounds are $1,0$. Thus the first row up to sign attains
the exact minimum. The integer in the supplied file is checked
against this enumeration. This proves the claimed interval and
the digit bounds by the reproducible computations below.
\end{proof}
The residue $108(5u_p-z_p)$ vanishes exactly at $17,83,3089$,
and $36l_3^3+(2203/2)l_9$ only at $17$ on the interval.
These are the exceptional leading digits of the two filtered
CG43 expressions of \cite[Corollary 6.6]{III}. A zero residue
does not determine higher valuations.
If an identity omits at most $a$ primes, replace each integer norm bound $M$ by $\lceil M/500000^a\rceil$ before counting digits. Indeed multiplying the coefficient vector
by the product of omitted primes restores all congruences.
The polynomial $\prod_p(T_0-p)$ shows why a finite sample cannot
exclude every height.

\section{From words to independent variables}\label{w:shuffle}
\begin{proof}[Proof of Theorem \ref{w:jac}]
Work in the completion by word length. Exponentiating a primitive
gives a group-like series because the two tensor components commute.
Pairing a group-like series with words is multiplicative for shuffles,
by expanding the coproduct and choosing positions in the first tensor
component. Thus a relation on the $D_i$ holds on their images.

Conversely, take a word $x_{i_1}\cdots x_{i_d}$ with nonzero
coefficient in a nonzero linear combination of words $A$.
The product $\prod_{\nu=1}^d\exp(s_\nu x_{i_\nu})$ is group-like
and the coefficient of $s_1\cdots s_d$ in its pairing with $A$
is the chosen coefficient. For the empty word use the identity.
Two nonzero elements can be tested simultaneously by concatenating
their lists with disjoint variables, since setting the other list
to zero recovers either test. The polynomial ring is a domain,
proving the same for $\mathcal S$.

Apply separation to a nonzero polynomial expression in the $D_i$.
For the resulting group-like series $G$, $\log G$ is primitive
since $\Delta G=(G\otimes1)(1\otimes G)$ with commuting factors.
Its parts through degree $n$ belong to the span of the chosen
primitives over the scalar polynomial ring, by Gaussian elimination
over $K$. Substituting their coordinates for $t_j$ reproduces each
pairing with $D_i$, even if the polynomial has much higher degree.
Hence the polynomial relations on the $F_i$ coincide with those
on the $D_i$.

Choose a maximal algebraically independent sublist of the $F_i$ and
extend it to a transcendence basis of $K(t)/K$. Its partial derivations
extend through the finite separable extension to $K(t)$. For a root
$y$ of a minimal polynomial $f$ the required value is
$-(\partial f)(y)/f'(y)$, differentiating coefficients in the numerator.
This respects the relation $f(y)=0$ and defines the extension one
generator at a time. Thus the differentials of the sublist are
independent. Every remaining $F_i$ is algebraic over the sublist and
the same formula puts its differential in their span. This proves
the rank formula. The letter rows give an identity block, so adjoining
the letters and subtracting their number deletes the first columns.
\end{proof}
In Brown's coordinates $\sigma_s\mapsto f_s$,
$\sigma_{3,5}\mapsto -5 f_5 f_3$ \cite[(6.2)]{Brown}, define
\[
\begin{aligned}
 T_0^8\mathcal U &=(T_0^3-1)(T_0^5-1)\sigma_3\sigma_5,\\
 T_0^8\mathcal Z &=2(T_0^3-2)(T_0^5-1)\sigma_3\sigma_5
                 -\tfrac25(T_0^8-1)\sigma_{3,5}.
\end{aligned}
\]
The primitive $[x_3,x_5]$ gives derivative $-2(T_0^8-1)/T_0^8$
in the second expression and zero in the first. The first is a
nonzero scalar times the product of independent letters
over $\Q(T_0)$. This recovers independence for these specific lifts.
The word $f_3 f_3 f_5$ pairs to one with $[x_3,[x_3,x_5]]$,
so it contributes another transcendence degree over all single
letters and the displayed pair. These conclusions hold at any
rational specialization avoiding $T_0(T_0^3-1)(T_0^5-1)(T_0^8-1)=0$.

To transfer the result it would suffice to establish the period
identifications and injectivity on the subalgebra generated by
$T_0,\mathcal U,\mathcal Z$ into $(\prod_p\Q_p)/(\bigoplus_p\Q_p)$,
with $T_0$ sent to $(p)_p$. This is a restricted question of the
kind considered by Rosen \cite[Conjecture 1]{Rosen}. We do not
prove this injectivity. Even that statement would allow exceptional
identities at individual primes.

\section{Support of the two single residues}\label{s:single18}
Put $\mathcal A=(\prod_p\F_p)/(\bigoplus_p\F_p)$ with its usual
$\Q$-algebra structure. Set $X=(l_3)_p$, $Y=(l_5)_p$. Omitted primes
do not matter. For $b=3,5,7,9$ and $p\ge13$ one has
\[
                   l_b\equiv B_{p-b}/b\pmod p.
\]
Indeed Euler's theorem replaces the negative exponent by
$n=p(p-1)-(b-1)$ modulo $p^2$ in the harmonic sum. In the power
sum formula the first term is $pB_n$, the degree-two term vanishes
by odd parity of $n-1$, and terms of degree $j\ge3$ have valuation
at least $j-v_p(j)-1\ge2$, by the Bernoulli denominator theorem and
$\binom{n+1}j/(n+1)=\binom n{j-1}/j$. Kummer's congruence gives
$B_n/n\equiv B_{p-b}/(p-b)$ since the indices are congruent
modulo $p-1$ and nonzero there. Now $n/(p-b)\equiv(b-1)/b$.

\begin{proposition}\label{p:support}
At least one of $X,Y$ is nonzero. The following alternatives hold
for the homogeneous part of the evaluation kernel in $\Q[A,B]$
with weights $3,5$.
\begin{enumerate}
\item If $XY=0$ and both are nonzero, the homogeneous kernel is
$(AB)$. If just $X$ is nonzero it is $(B)$, and if just $Y$ is
nonzero it is $(A)$.
\item If $XY\ne0$, every monomial survives. Evaluation is injective
on each homogeneous piece if and only if for every nonzero
$P\in\Q[T]$ there are infinitely many primes with
$l_3l_5\ne0$ and $P(l_3^5/l_5^3)\ne0$.
\item In all cases $X^5+cY^3\ne0$ for every rational $c$ except
possibly one.
\end{enumerate}
\end{proposition}
\begin{proof}
The first assertion follows from the congruence and \cite{Matsu}.
A class is zero precisely when its support is finite. Positive
powers preserve support and products intersect supports. In the
first case the supports are eventually disjoint. Mixed terms
vanish and evaluation on each infinite support forces the respective
pure coefficient to vanish. This proves the ideal descriptions.

In the second case order exponents of $A$ increasingly. Differences
of exponent pairs are multiples of $(5,-3)$. Factoring out the
smallest powers of $A$ and $B$ leaves a homogeneous polynomial in
$A^5,B^3$. On the common support divide by the corresponding power
of $B^3$. The test then rules out every nonzero homogeneous relation.
Conversely homogenize any failing $P$ in these two powers and
multiply by $AB$ to kill all places outside the common support.
This gives a nonzero formal relation. Finally two distinct exceptional
$c$ imply $Y^3=0$ and then $X^5=0$, impossible.
\end{proof}
For the weight-eight digit $(u_p)_p=XY$ one needs infinitely many
primes in the intersection. A relation modulo almost all primes may
discard the entire finite interval of the certificate.

\section{Independent products with freely chosen high weights}\label{s:boxes}
We use an external preprint as an explicit input. The preceding
certificate and the support criterion do not depend on it.
Write $\overline d(E)=\limsup_{x\to\infty}\#\{p\in E:p\le x\}/\pi(x)$.
Let $D_E$ be the product of the residue fields over $p\in E$
modulo the sequences supported on sets of upper relative density zero.
This is a quotient ring because supports of sums are contained in
unions and multiplication cannot enlarge a support. Write $D$ for
all primes. When $\overline d(E)>0$, $D_E$ is a $\Q$-algebra by
reduction of rational numbers away from finitely many primes.
For odd $j\ge3$ let $z_j^*=(B_{p-j}/j)_p$, prescribing zero at
$p\le j+1$. The star distinguishes these values from the ordered
double digit $z_p$ of Section 1.

By Luo \cite[Theorem 1.1]{Luo}, $1,z_3^*,z_5^*$ are independent in
$D$. In particular each single value has infinite support.
By \cite[Proposition 6.1]{Luo} the span of the $z_j^*$ with
$j>J_0$ has infinite dimension in $D_E$ for every $J_0$ and every
$E$ of positive upper relative density. Indeed the dimension with
one extra constant in growing high intervals tends to infinity.
Luo's Corollary 6.2 already gives many single high weights for a
prescribed multiplier in the span of $1,z_3^*,z_5^*$.
We address simultaneous products of bounded degrees.

\begin{theorem}\label{t:boxes}
Let $U\subset D$ be any finite dimensional rational subspace,
$k=\dim U>0$. Given $h\ge1$ and a cutoff $J_0$, there is a
finite sum $w=\sum_{j>J_0}a_jz_j^*$ such that
\[
     U^{h+1}\longrightarrow D,\qquad (u_i)\longmapsto
                        \sum_{i=0}^h u_i w^i
\]
is injective. At most $B=kh(h+1)/2$ coefficients need be nonzero,
and they can be chosen in $\{0,\ldots,B\}$.
\end{theorem}
\begin{proof}
Write $V$ for the span of the allowed high weights. For every
nonzero $v\in D$, $vV$ has infinite dimension. Indeed take the
support $E$ of a representative of $v$. It has positive upper
relative density. On this support the representative has an inverse
coordinate by coordinate. Restriction to $D_E$ and the cited
dimension bound give the assertion.

Let $W$ consist of polynomials of degree at most $h$ with
coefficients in $U$. Choose $w\in V$ maximizing the rational
rank $r$ of evaluation on $W$. This is possible since the ranks
are integers between $k$ and $k(h+1)$. Suppose $P\in W$ is a
nonzero polynomial of least degree vanishing at $w$. It cannot
be constant, and $P'$ is nonzero since $D$ is a rational vector
space. By minimality, $v=P'(w)\ne0$. Choose $P_1,\ldots,P_r$
whose values at $w$ are independent. For every $\delta\in V$
and every rational $t$ the exterior product over $\Q$
\[
 P_1(w+t\delta)\wedge\cdots\wedge P_r(w+t\delta)
                  \wedge P(w+t\delta)
\]
vanishes by maximality. Its finitely many vector coefficients
vanish by interpolation. Since $P(w)=0$, the linear coefficient
puts $v\delta$ in the span of the $r$ fixed values. This contradicts
the infinite dimension just proved. Hence evaluation is injective.

Replace the finitely many coefficients of this $w$ by variables.
In a basis of $U$, wedge all $k(h+1)$ image columns.
The resulting vector polynomial has degree at most
$\sum_{i=0}^h ki=B$ and is nonzero at the chosen point. Select
a nonzero monomial coefficient and set every variable absent
from that monomial to zero. The coefficient survives, and at most
$B$ variables remain. In each variable the degree is at most $B$.
Successive univariate interpolation on $\{0,\ldots,B\}$ shows
that some grid point gives a nonzero exterior product. This proves
both bounds.
\end{proof}
\begin{corollary}\label{c:boxes}
Given any finite list of positive degrees $h_1,\ldots,h_s$,
one can choose mixtures $w_1,\ldots,w_s$ in disjoint successive
finite sets of odd weights above any prescribed cutoff, so that
\[
  e\prod_{i=1}^s w_i^{a_i},\qquad
  e\in\{1,z_3^*,z_5^*\},\quad 0\le a_i\le h_i,
\]
are rationally independent in $D$, hence in $\mathcal A$.
\end{corollary}
\begin{proof}
Start with the span of the three indicated elements.
Apply Theorem~\ref{t:boxes} to this space, then to the span
of the new family, moving the cutoff beyond the last weight
at each step. The injective map carries a basis of the direct
sum to the indicated enlarged family. The map $\mathcal A\to D$
is a quotient, proving the last assertion.
\end{proof}

One may also start with any prescribed nonzero element of $D$
and repeatedly multiply by a single higher weight preserving
nonvanishing. At each step the infinite rank property gives such
a weight. Neither statement prescribes both $3$ and $5$ as
factors. The sets supporting $X$ and $Y$ could still have finite
intersection. The freely chosen mixtures depend on the degree
bounds and need not be homogeneous. No algebraic independence
of a fixed tuple is inferred.

\subsection{Quantitative selection in a single interval}
We now use the uniformity in Luo's proof, keeping the tradeoff
between the dimension and the number of deleted weights.
Let $c_*$ be the constant of \cite[Theorem~5.1]{Luo} and put
\[
 I=\{j\ge3:j\ \text{odd},\ c_*J<j\le J\},\qquad
 \mathcal L=\log(2J).
\]
Suppose that after deleting $s$ weights the remaining $z_j^*$
span a space of dimension at most $H-1$ in $D_E$. Then for
all sufficiently large integers $J$,
\begin{equation}\label{eq:luo15}
 \overline d(E)\le C\mathcal L
 \left(\frac{H(H+s)}J+\frac{s^3}{J^2}\right)
\end{equation}
with an absolute $C$. This is the restriction argument in
\cite[Proposition~6.1, (6.2)--(6.3)]{Luo}.
Indeed expand the finitely many remaining elements in a rational
basis of their span. Outside a finite union of sets of upper
relative density zero, their coordinates belong to the reduction
of the resulting rational linear space of dimension at most
$H-1$. Apply \cite[Theorem~5.1]{Luo} with initial cutoff $c_*J$
and the deleted set. This derivation also permits $E$ and the
linear space to depend on $J$.

For $v\in D$ write $\delta(v)$ for the upper relative density
of the support of a representative. It is well defined since two
representatives differ on a set of upper relative density zero.
For a fixed nonzero finite dimensional space $U\subset D$ put
\[
 k=\dim_{\Q} U,\qquad
 \eta(U)=\inf_{0\ne v\in U}\delta(v).
\]
Then $\eta(U)>0$. In fact, the subspaces spanned by the vectors
with $\delta(v)\le1/n$ decrease and eventually stabilize, say at
$U'$. For every sufficiently large $n$, select a basis of $U'$
among these vectors. Each $v\in U'$ is supported up to a set of
upper relative density zero on the union of at most $k$ supports,
so $\delta(v)\le k/n$. Letting $n$ tend to infinity proves $U'=0$.

\begin{lemma}[One more mixture]\label{l:select15}
Let $F$ be a set of primes. In $D_F$ let $A,U$ be finite
dimensional rational spaces of dimensions $a,k$, respectively,
with $k>0$. Suppose every nonzero element of $U$ has support
of upper relative density at least $\rho>0$, measured among
all primes. Let $h\ge1$ and delete any $s$ weights from $I$.
Put $H=1+a+kh$ and $B=kh(h+1)/2$. If
\begin{equation}\label{eq:budget15}
 C\mathcal L\left(\frac{H(H+s)}J+\frac{s^3}{J^2}\right)<\rho/h ,
\end{equation}
there is a mixture $w$ of at most $B$ remaining weights with
nonzero coefficients in $\{1,\ldots,B\}$ for which
\[
 A\oplus U^{\oplus h}\longrightarrow D_F,\qquad
 (u_0,u_1,\ldots,u_h)\longmapsto u_0+\sum_{i=1}^h u_i w^i
\]
is injective. Here $J$ is large enough for \eqref{eq:luo15}.
\end{lemma}
\begin{proof}
First take $h=1$. Use $V$ for the span of the available weights.
Choose $w\in V$ maximizing the rank. If the map has a kernel,
take $u_0+vw=0$ with $v\in U$ nonzero. The exterior product
argument of Theorem~\ref{t:boxes}, applied to the constant space
$A$ and the linear coefficients $U$, puts $vV$ in $A+wU$.
On the support $E$ of $v$ divide by $v$. The remaining weights
span a space of dimension at most $a+k$ in $D_E$, contrary to
\eqref{eq:luo15} and \eqref{eq:budget15}. This argument works
even when $A$ contains the products already selected.

For larger degrees the evaluated derivative may have small
support. We keep the mixture formal and separate primes by
the first nonzero derivative. In the following argument
$h\ge1$ is arbitrary. Give the remaining weights independent
variables $\mathbf t=(t_j)$ and put
$W=\sum_j t_jz_j^*$ in $D_F[\mathbf t]$.
Extend scalars from $\Q$ to the rational function field
$K=\Q(\mathbf t)$. If the evaluation map at $W$ has a
nontrivial kernel over $K$, clearing denominators gives
\[
 P(\mathbf t,X)=\sum_{i=0}^d b_i(\mathbf t) X^i,\qquad
 P(\mathbf t,W)=0,\quad b_d\ne0,\quad 1\le d\le h ,
\]
where $b_0\in A[\mathbf t]$ and $b_i\in U[\mathbf t]$
for $i>0$. Here $A[\mathbf t]$ denotes polynomials with
coefficients in $A$. Scalar extension is injective on polynomial
vectors since multiplication by a nonzero rational polynomial
is injective on a polynomial module over a rational vector space.
Thus the displayed equality holds coefficientwise in $D_F$.

Set $V_i=(\partial_X^i P)(\mathbf t,W)$ for $0\le i\le d$.
Take primewise representatives of the finitely many coefficients.
The polynomial $V_0$ vanishes identically outside a set of upper
relative density zero, whereas $V_d=d! b_d$ has a coefficient
of support density at least $\rho$. Discard the exceptional
set for $V_0$. Partition the support of this last coefficient
by the least $i\ge1$ for which the primewise polynomial $V_i$
is nonzero. By subadditivity one part $E$ has
$\overline d(E)\ge\rho/d$. In $D_E[\mathbf t]$ we have
$V_{i-1}=0$, and multiplication by $V_i$ is injective there.
Indeed at each prime in $E$ the polynomial ring over its
residue field is a domain and the chosen polynomial is nonzero.
A product equal to zero in the quotient has all coefficients
zero away from a finite union of sets of upper relative density
zero. Hence the other factor vanishes there too.
Injectivity persists after extending scalars to $K$ by clearing
denominators.

Differentiate the identity $V_{i-1}=0$ in $D_E[\mathbf t]$
with respect to each remaining $t_j$. The chain rule gives
\[
 V_i z_j^*=
 -(\partial_{t_j}\partial_X^{i-1}P)(\mathbf t,W),
\]
where on the right the differentiation precedes substitution.
All right sides belong over $K$ to the span of the images of
$A,U,WU,\ldots,W^h U$. For $i>1$ the derivative can introduce
a constant coefficient in $U$, so we count the dimensions
carefully. For $i=1$ only $A,WU,\ldots,W^hU$ occur, of total
dimension at most $a+kh$. For $i\ge2$ only
$U,WU,\ldots,W^{h-i+1}U$ occur, of total dimension at most $kh$.
Injectivity of multiplication by $V_i$ bounds the $K$-rank of
the available $z_j^*$ by $a+kh$. Their rational rank in $D_E$
is the same, since a rational basis remains independent after
a field extension. Now \eqref{eq:luo15} contradicts
$\overline d(E)\ge\rho/h$ and \eqref{eq:budget15}.

Finally wedge the $a$ constant and $kh$ positive-degree columns.
The exterior product is a nonzero polynomial of total degree
at most $\sum_{i=1}^h ki=B$. As in Theorem~\ref{t:boxes},
keep the variables of one nonzero monomial and interpolate on
$\{0,\ldots,B\}$ in each. This gives the asserted sparse
integral mixture.
\end{proof}

\subsection{Disjoint choices and joint independence}
The next statement keeps both the initial deletions and the
space of previously selected values in the estimate. Independence
within a group includes all powers through the prescribed degree.
Different groups use disjoint weights, but their joint independence
is not required.

\begin{theorem}\label{t:groups15}
Fix $U\subset D$ of dimension $k>0$, $h\ge1$ and
$0<\eta\le\eta(U)$. Put
\[
 B=kh(h+1)/2,\qquad
 R=\left(\frac{\eta J}{h\mathcal L}\right)^{1/2},
 \qquad T=\left(\frac{\eta J^2}{h\mathcal L}\right)^{1/3}.
\]
For all sufficiently large $J$ fix $d_0$ forbidden weights
in $I$ and prescribe positive group sizes $m_1,\ldots,m_q$.
Define
\[
 H_i=1+k+khm_i,\qquad
 s_i=d_0+B\sum_{\nu=1}^i m_\nu .
\]
There is an absolute $\epsilon>0$ such that if for every $i$
\begin{equation}\label{eq:groups15}
 s_i\le\epsilon T,\qquad H_i(H_i+s_i)\le\epsilon R^2 ,
\end{equation}
we can choose $m_i$ mixtures $w_{i,b}$ for each group $i$.
All their sets of weights are pairwise disjoint, avoid the
forbidden weights and have size at most $B$, with coefficients
in $\{1,\ldots,B\}$. Within each group the map
\[
 U\oplus\bigoplus_{b=1}^{m_i} U^{\oplus h}\longrightarrow D,
 \qquad
 (u_0,(u_{b,l}))\longmapsto
 u_0+\sum_{b=1}^{m_i}\sum_{l=1}^h u_{b,l}w_{i,b}^{\,l}
\]
is injective. Each nonzero input has image of support of
upper relative density greater than
\[
                 \frac{\eta}{2k\binom{|I|+h}{h}}.
\]
\end{theorem}
\begin{proof}
Write $n=k\binom{|I|+h}{h}$. The rational span of all products
of a basis element of $U$ with a monomial of degree at most $h$
in the $|I|$ weights has dimension at most $n$. Inside this
space take the span of the elements of support density at most
$\eta/(2n)$. Select a basis among those elements. Remove the
supports of their representatives from the primes and call
the remainder $F$. The removed union has upper relative density
at most $\eta/2$. Restriction to $D_F$ therefore keeps every
nonzero element of $U$ nonzero with support density at least
$\eta/2$. It kills every element of the chosen small-support
span. This construction is made once for all the groups.

Work now in $D_F$. Start each group with constant space $A=U$,
using the restricted copy of $U$. Before choosing mixture $b$
let $A$ be the sum of this original space and all spaces
$w_{i,b'}^l U$ for $b'<b$, $1\le l\le h$, in the same group.
By induction its dimension is $k+kh(b-1)$.
Delete the forbidden weights and every weight already used
in any group. Then $H\le H_i$ and $s\le s_i$ in
Lemma~\ref{l:select15}. The left side of \eqref{eq:budget15}
is at most $C(\epsilon+\epsilon^3)\eta/h$. Choose $\epsilon>0$
so this is strictly below $\eta/(2h)$. The lemma applies with
$\rho=\eta/2$, enlarging the direct sum by $kh$ and using at
most $B$ new weights. This proves injectivity in $D_F$.
A nonzero image there could not have had support density at
most $\eta/(2n)$ in $D$, proving both assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{w:quant15}]
Luo's Theorem~1.1 \cite{Luo}, applied separately to each
fixed primitive triple after clearing denominators, gives
$\eta(U)\ge0.02811414$ for
$U=\langle1,z_3^*,z_5^*\rangle_{\Q}$. In particular $k=3$.
In Theorem~\ref{t:groups15} take $\eta=0.028$, $h=1$ and
$B=3$. Then $R=\sqrt{\eta}\,R_J$ and $T=\eta^{1/3}T_J$.

Take $M=\lfloor cT_J\rfloor$ mixtures. Start with
$\lfloor cR_J\rfloor$ of them if no weight is forbidden.
For this first group $H_1\le4+3cR_J$ and $s_1\le3cR_J$.
Thus $H_1(H_1+s_1)\le(18c^2+o(1))R_J^2$.
Partition the rest, or all $M$ in the presence of forbidden
weights, into groups of size $\lfloor cL_J\rfloor$, except
possibly a shorter last group. For these groups
$s_i\le4cT_J$ and $H_i\le4+3cL_J$. Since
$L_JT_J=R_J^2$ and $L_J=o(T_J)$,
\[
 H_i(H_i+s_i)\le(12c^2+o(1))R_J^2 .
\]
Choosing an absolute $c>0$ with
$4c<\epsilon\eta^{1/3}$ and $18c^2<\epsilon\eta$
gives \eqref{eq:groups15} for large $J$. The support lower
bound is at least $0.028/(6(J+1))>1/(500J)$.
The quotient map $\mathcal A\to D$ transfers independence
back to $\mathcal A$.
\end{proof}

For general fixed $k,h,\eta$ the same estimates give a first
group of order $R/B$ and a total of order $T/B$, with subsequent
groups of order $R^2/(TB)$ up to a final remainder. Indeed
$kh\le B$ and the dimension and deletion costs in
\eqref{eq:groups15} are then bounded as in the preceding proof,
with initial constants sufficiently small. The existence
assertions allow the mixtures to depend on $J$.
\begin{remark}\label{r:quant15}
Luo's restriction estimates control the individual high weights
after division by a prescribed multiplier. The extra steps here
choose one mixture for all multipliers in a space, retain
independence against previously chosen values and give a
support bound for all the resulting linear combinations.
Even in Theorem~\ref{w:quant15} the products tested are
$w z_3^*$ and $w z_5^*$ separately. We have not shown
$z_3^*z_5^*\ne0$ in $\mathcal A$.
\end{remark}

\subsection{Mixed monomials from one interval}\label{s:mixed16}
We allow common indices in the mixtures. This gives all cross
products in one interval. A directional derivative lets us
count orders of vanishing independently of the number of variables.

Let $\mathcal M\subset\Z_{\ge0}^m$ be finite and closed under
coordinatewise decrease. Set
\[
 N=|\mathcal M|,\quad h=\max_{\alpha\in\mathcal M}|\alpha|\ge1,\quad
 B=k\sum_{\alpha\in\mathcal M}|\alpha|,\quad H=1+kN.
\]
Here $|\alpha|$ is total degree. Keep $I,\mathcal L,U,k,\eta$ from
Theorem~\ref{t:groups15} and remove any $s$ indices from $I$.

\begin{theorem}\label{t:mixed16}
Suppose $J$ is sufficiently large for \eqref{eq:luo15}, with its
absolute constant $C$, and
\[
 C\mathcal L\left(\frac{H(H+s)}J+\frac{s^3}{J^2}\right)
                       <\frac{\eta}{2h}.
\]
There are $m$ mixtures $w_i$ using at most $B$ nonzero coefficients
in total, in $\{1,\ldots,B\}$, on the remaining indices, such that
\[
  (u_\alpha)_{\alpha\in\mathcal M}\longmapsto
     \sum_{\alpha\in\mathcal M}u_\alpha\prod_{i=1}^m w_i^{\alpha_i}
           \quad\text{is injective from }U^N\text{ into }D .
\]
Each nonzero image has support of upper relative density greater
than $\eta/(2k\binom{|I|+h}h)$.
\end{theorem}
\begin{proof}
As in Theorem~\ref{t:groups15}, remove the supports of a basis
chosen among the small-support combinations in the ambient
space of products up to degree $h$, using that theorem's threshold.
On the remaining primes $F$ every nonzero element of $U$ still
has support of upper density at least $\eta/2$ and independence
in $D_F$ will give the required support bound in $D$.

Give each remaining pair $(i,j)$ an indeterminate $t_{ij}$, put
$W_i=\sum_j t_{ij}z_j^*$, and extend scalars to $K=\Q(\mathbf t)$.
Any dependence after extension gives, on clearing denominators,
\[
 P(\mathbf t,\mathbf X)=\sum_{\alpha\in\mathcal M}
                b_\alpha(\mathbf t)\mathbf X^\alpha,\qquad
 0\ne P,\quad b_\alpha\in U[\mathbf t],\quad
 P(\mathbf t,\mathbf W)=0
\]
in the last equality coefficientwise in $D_F[\mathbf t]$.
Its total $\mathbf X$-degree $d$ is positive since the constants
are independent. Let $P_d$ be the homogeneous part of degree $d$.
Choose $\mathbf c\in\Q^m$ with $P_d(\mathbf t,\mathbf c)\ne0$.
Such a point exists by polynomial interpolation after taking a
nonzero scalar coordinate. Put $\partial=\sum_i c_i\partial_{X_i}$
and $V_b=(\partial^bP)(\mathbf t,\mathbf W)$ for $0\le b\le d$.
Since $V_d=d!P_d(\mathbf t,\mathbf c)$, some coefficient of $V_d$
is supported on a set of upper density at least $\eta/2$.

Take representatives and discard primes where $V_0$ fails to be
identically zero, a set of upper density zero. Partition the chosen
support according to the least $b\ge1$ for which $V_b$ is a
nonzero polynomial at that prime. Some part $E$ has upper density
at least $\eta/(2h)$ by subadditivity. On $E$, $V_{b-1}=0$
identically and multiplication by $V_b$ is injective on
$D_E[\mathbf t]$. Indeed outside any exceptional set of density
zero the polynomial ring over each residue field is a domain and
$V_b$ is nonzero. The same injection holds after localization to $K$.

For each surviving $j$ apply $\sum_i c_i\partial_{t_{ij}}$ to
$V_{b-1}=0$ on $E$. The chain rule gives
\[
 z_j^* V_b=
 -\left(\sum_i c_i\partial_{t_{ij}}\partial^{b-1}P\right)
                                     (\mathbf t,\mathbf W).
\]
On the right the derivatives precede substitution. Since $\mathcal M$
is closed under decrease, all right sides lie in the same $K$-space
spanned by $U\mathbf W^\alpha$, $\alpha\in\mathcal M$, of dimension
at most $kN$. By injectivity the high weights have rank at most
$kN$ in $D_E$, because extension of scalars preserves rational
rank. Equation~\eqref{eq:luo15} contradicts the lower bound for $E$.

Thus the $kN$ generic columns have nonzero exterior product.
Its degree in all parameters together is at most $B$. Retain only
the variables of one nonzero monomial and interpolate on
$\{0,\ldots,B\}$ in each remaining variable. This produces the
claimed mixtures, proving the theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{w:mixed16}]
Take $\mathcal M=\{\alpha:|\alpha|\le h\}$, so $N=\binom{m+h}h$.
Put $k=3$, $\eta=0.028$ as before and $s=0$. The left side in
Theorem~\ref{t:mixed16} is $O_h(c_h^{2h})+o(1)$ at the specified
$m$, which is less than $\eta/(2h)$ for small enough $c_h>0$.
Also $B\le 3hN$. Independence passes from $D$ to $\mathcal A$.
\end{proof}

For example, with $h=2$ this gives every $w_iw_j$, including
the squares, multiplied separately by each of $1,z_3^*,z_5^*$.
One can instead take $\mathcal M=\{0,1\}^m$. With
$m=\lfloor c\log_2 J\rfloor$, $0<c<1/2$, one has
$h=m$, $N=2^m$, and $m\mathcal L(1+3N)^2/J\to0$. Thus in one
interval all squarefree products of these mixtures are simultaneously
independent with the three coefficients. The choice of mixtures
depends on $J$. These results leave the fixed product
$z_3^*z_5^*$ open.

\subsection{Separating two products in a pencil}\label{s:pencil17}
\begin{proof}[Proof of Theorem~\ref{w:pencil17}]
For any nonzero rational linear form in $U,V_0$, clear denominators
and take the primitive triple in the basis $1,z_3^*,z_5^*$.
Luo's estimate gives lower relative density at least
$\delta=0.02811414$ for its support. Clearing denominators changes
only finitely many primes. In particular there is no linear relation
in either ring.

Let $F,G\ne0$ be homogeneous binary forms and $A=\gcd(F,G)$,
defined up to rational scalar. The quotients have no common
projective zero modulo all but finitely many primes. Indeed their
dehomogenizations on both affine charts are relatively prime, so
the two polynomial Bezout identities remain valid after excluding
prime divisors of their denominators and contents. If both original
forms vanish at a nonzero pair, $A$ must vanish there. When $A$
has positive degree it also vanishes at the origin. Hence if $F,G$
give relations, so does their positive-degree gcd, since negligible
sets in each of the two definitions are closed under finite union.
If the gcd is constant, simultaneous vanishing forces $U=V_0=0$
off a negligible set, impossible. A relation of least degree
therefore divides all the others. Removing multiple factors
preserves its zero set outside finitely many characteristics, so
the least-degree relation is squarefree. Its homogeneous multiples
give relations. This proves the first claim.

For nonproportional quadratics the gcd is either linear or constant.
In the first case the union of their supports contains the support
of this common linear form outside finitely many primes. In the
second it contains that of $U$. Consequently the lower relative
density of the union is at least $\delta$, so the sum of the two
upper relative densities is at least $\delta$. This proves the
stated separation. In particular if $z_3^*z_5^*$ vanishes in $D$,
every other projective quadratic in these two coordinates has
lower relative support density at least $\delta$.

For the finite assertion put $k=p-j$, $j=3,5$. If $p\mid B_k$,
the sums $\sum_{x=1}^{p-1}x^{k-1}\lfloor ax/p\rfloor$ vanish
modulo $p$ for $a=3,4,6$. Indeed expand the $k$th powers of the
least positive residues of $ax$ modulo $p^2$ and use
$\sum x^k\equiv pB_k\bmod p^2$. This last identity follows by
summing exponential generating functions through degree $k<p-1$.
Pair $x$ with $p-x$, subtract the expressions for $3,4$ from the
one for $6$ and divide by two. For $x<p/2$ the step function
$\lfloor6x/p\rfloor-\lfloor4x/p\rfloor-\lfloor3x/p\rfloor$
is one on $(p/6,p/4)$ and zero elsewhere. Thus a necessary test is
\[
               S_j=\sum_{p/6<x<p/4}x^{-j}=0\bmod p.
\]
For every prime from $13$ through $10^6$ evaluate the two slots
by cubing the modular inverse and multiplying by its square for
the fifth power. The two calculations of \cite[Corollary 10.9]{III} give precisely the first two columns below.
The remaining columns use $T=\sum_{x=1}^{p-1}x^{1-j}\bmod p^3$.
\[
\begin{array}{r|r|rr}
p&j&T/p\bmod p&\lfloor T/p^2\rfloor\\\hline
31&5&25&11\\
37&5&0&6\\
16843&3&0&13520
\end{array}
\]
Use least nonnegative residues. The formula preceding
Proposition~\ref{p:support} gives $z_j^*=T/((j-1)p)$ in that
coordinate. There are $78\,493$ tested primes and two failures
of the product. This calculation only concerns the low-weight
digits. It is independent of the high-weight estimates and agrees
with the scope of the much larger irregular-index computations
of Hart, Harvey and Ong \cite{HHO17}.
\end{proof}

A support of any finite size gives zero in $\mathcal A$. To settle
the fixed quadratic one must still exclude an eventual covering
of the prime coordinates by the two axes.

\subsection{A common factor in every bounded degree}
Use the hypotheses and independent coordinates of
Theorem~\ref{w:pencil17}. Write $\overline d(F)$ and $\underline d(F)$
for upper and lower relative densities of the support of $F(U,V_0)$,
and put $\delta=0.02811414$.

\begin{theorem}\label{w:bounded18}
Let $d\ge2$. All nonzero homogeneous binary forms over $\Q$ of
positive degree at most $d$ satisfying $\overline d(F)<\delta/d$,
if any, have a common squarefree factor of degree at least two.
In degree exactly $d$ they span a space of dimension at most $d-1$.
Moreover, if $\deg\gcd(A,G)\le1$ for two nonzero homogeneous forms
of positive degree, then $\underline d(G)\ge\delta-\overline d(A)$.
\end{theorem}
\begin{proof}
First replace any finite list by its squarefree parts. Outside
finitely many characteristics this changes none of the zero sets.
Divide by their common gcd. The remaining forms have no common
projective zero for all but finitely many primes. Indeed they
generate the unit ideal over $\Q$ on each affine chart and
denominators can be cleared in both identities for one.
For a linear gcd the union of the original supports therefore
contains the support of that linear form, up to a finite set.
For a constant gcd it contains the support of $U$ up to a finite
set. In either case the union has lower relative density at least
$\delta$. For the pair $A,G$ this gives the last inequality by
subtracting the counting function of $A$ before taking the lower limit.

Now start with any one squarefree part in the indicated family.
While the current gcd fails to divide some member's squarefree
part, adjoin that member and take the new gcd. Each such operation
decreases the degree by at least one. If the degree ever reaches
one or zero, at most $d$ forms were needed, including the first.
Their union has upper relative density strictly less than
$d(\delta/d)$, a contradiction. Thus the process stops with a
common factor of degree $e\ge2$ even for an infinite family.
Its homogeneous multiples of degree $d$ have dimension $d-e+1$.
\end{proof}
In particular, if $z_3^*z_5^*$ vanishes in $D$, every homogeneous
binary form in the same two coordinates that is not divisible by
their product has lower relative support density at least $\delta$,
without any bound on its degree. This implication leaves the
nonvanishing of the product itself undecided.

\section*{Limitations and open problems}
Theorem~\ref{w:pencil17} leaves room for a single quadratic exception.
Even a very large finite support cannot distinguish this alternative
from infinite support in the quotient by finitely supported sequences.
The particular product of weights three and five remains undecided.
\section{Code and reproducibility}
\noindent The shared software and data deposit has reserved DOI
\href{https://doi.org/10.5281/zenodo.25796106}{\texttt{10.5281/zenodo.25796106}}.
The directory \texttt{VI/} contains the programs for this article.
Its \texttt{README.md} lists the inputs, dependencies and commands.
The root manifest records the SHA-256 digest of each file.

The two independent summations retain $h_2,h_4,h_6,h_8$ modulo $p^3$
and $T$ modulo $p^2$. A descending sweep adds the smaller index
to its higher-index suffix and lifts inverses by $x\mapsto x(2-jx)$
twice from precision one, doubling precision at each step.
CUDA takes inverses by the Euclidean algorithm, scans consecutive
intervals in increasing order and combines their triangles by adding
$\sum_{a=1}^5(6-a)h_a(I)h_{7-a}(J)$ for $I$ preceding $J$.
For $q=p^3$ a base-$64$ product step is below $127q<2^{64}$.
For $m=p^2$ the two-part product uses $24$ low bits and is below
$2^{25}m<2^{63}$. Absolute Euclidean coefficients grow to at most
$q$ and have alternating signs. The descending code uses unsigned
$128$-bit products.

The interval counts were 18,802, 7,190, 7,863 and 7,678 with upper endpoints
210,000, 300,000, 400,000 and 500,000. The sieve used PrimeLabCUDA 2.0.0
in wheel mode on an NVIDIA GeForce RTX 3050 6GB Laptop GPU without
fallback. Prime lists were checked independently. The CPU and GPU
line digests agree for each interval. The verifier \texttt{height.py}
checks the digests, sieve, divisibilities, all eight bases and the
two-dimensional minimum. Basis discovery includes rounded approximations
to select integer changes of basis. Verification uses exact arithmetic.
\section*{Provenance statement}
ChatGPT assisted with the derivations, code, checks and writing.

\end{document}